\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage{hyperref}
\newtheorem{thm}{Theorem}

\author{Hsi-Che Zhou\\{\small Manuscript for independent review}}
\date{December 31, 2026}
\title{A polyhedral lower bound and an integer correction\\ for independent sets in forests}
\begin{document}\maketitle
\begin{abstract}
Let $\mu(F)$ and $\alpha(F)$ denote the uniform mean independent-set size and independence number of a nonempty forest $F$. We establish
\[
 0.473282033\le\inf_F\frac{\mu(F)}{\alpha(F)}<0.473282033405.
\]
A two-colour recursive state space and a rational polyhedral certificate yield the lower bound; an explicit tree yields the upper bound. At $c=0.473282033$, put $x=\mu-c|A|$, $u=-\log t$, $b=\log(9/5)$, $a=13/9-3c$ and $e=4/9$, where $t$ is root absence probability and $d$ is the conditional mean response. For the specified $A$-rooted forests and $p\in[.122,.14]$, we prove
\[
 x-pd\ge(a-pe)u/b+.003\operatorname{dist}(u/b,\mathbb Z)+3\cdot10^{-9}N,
\]
where $N$ counts components other than a distinguished four-vertex rooted tree. At $u=kb$ the unique minimizer consists of $k$ copies of that tree. The certificates use integer arithmetic; the unrestricted sharp constant remains undetermined.
\end{abstract}
\section{Reduction to a two-colour recursion}
Let $\mu$ denote the uniform mean and $\alpha$ the independence number. We consider the extremal mean problem associated with the peak question in \cite{F}. The reduction below is also used in our companion work on degree bounds. Set $c=473282033/10^9$.
\begin{thm}
For every nonempty forest there is a tree of no greater order and no larger $\mu/\alpha$, either a singleton or bipartite with parts $A,B$ such that every vertex of $B$ has degree at least two. In the latter case $A$ is the unique maximum independent set. The maximum degree does not increase.
\end{thm}
\begin{proof}
Among nonempty forests of at most the given order and maximum degree, minimize the ratio and break ties by smallest order. By additivity the minimizer $T$ is connected. Fix any maximum independent set $A$ and set $B=V(T)\setminus A$. Suppose $uv$ is an edge within $B$. Let $T_1,T_2$ be the two sides after deleting it, with endpoints $u_1=u,u_2=v$. Each $A_i=A\cap V(T_i)$ is maximum on its side, since a larger replacement on either side is compatible with the opposite $A_j$. Thus
\[
 \alpha(T_i-u_i)=\alpha(T_i)=|A_i|>0 .
\]
Take independent uniform independent sets on the two sides and condition on not selecting both endpoints. This yields the uniform law on $T$. If $p_i$ is the unconditioned probability of selecting $u_i$, its new probability is $p_i(1-p_j)/(1-p_ip_j)$. Given its own endpoint status, the law within each side is unchanged. Hence
\[
 \mu(T)=\sum_{i=1}^2\big((1-w_i)\mu(T_i)+w_i\mu(T_i-u_i)\big),
 \qquad w_i=\frac{p_j(1-p_i)}{1-p_ip_j},\quad j\ne i .
\]
All four smaller forests have strictly larger normalized means by minimality. The convex combinations preserve their denominators on each side, a contradiction. This applies to every choice of $A$.

If a leaf lies in $B$, swap it for its neighbour in $A$. Unless $T=K_2$, this gives a maximum set whose complement contains an edge. The ratio of $K_2$ is $2/3$, exceeding the singleton ratio $1/2$. Every nonempty $S\subseteq B$ now has $|N(S)|\ge |S|+1$ by counting incident edges in a forest. Replacing any part of $A$ by $S$ strictly reduces its size. This proves uniqueness.
\end{proof}
\begin{thm}
For nonempty forests $F$,
\[
 c\le\inf_F\frac{\mu(F)}{\alpha(F)}<.473282033405.
\]
\end{thm}
\begin{proof}
Consider bipartite forests with one distinguished root per component, all roots of colour $h$ ($1$ for $A$, $0$ for $B$). Write $t$ for the probability that all roots are absent, $x=\mu-c|A|$, $d$ for the mean minus the conditional mean given this absence, $z=x-d$ and $y=x+tz$. Under union $t$ multiplies and $x,z$ add. Append to $(T,X,Y)$ a new tree by putting a root of colour $h$ above the roots of an opposite-colour forest $(t,x,y)$. Conditioning gives the image
\[
 \left(\frac{T}{1+t},X+B,X+B+\frac{Y-X+T(x-hc)}{1+t}\right),
 \qquad B=\frac{y+t}{1+t}-hc .
\]
In particular the new tree alone has cost $B$ and deletion response $B+hc-x$.

The data in \texttt{Forest\_lower\_473282033.py} specify sets $V_1,V_0$ of 213 and 413 triples on the grid $10^{-10}\mathbb Z^3$. Use their convex hulls enlarged by the positive $x,y$ rays. Both contain $(1,0,0)$ and lie in $0\le t\le1,\ x\ge0$. For each colour the checker tests all 87969 ordered generator pairs. It projects onto $(t,y-x)$ and solves for barycentric weights in a supplied triangle of generators, possibly translated by ten units along either ray. It verifies a nonzero denominator, nonnegative weights summing to one and a nonnegative remaining displacement along $(0,1,1)$. These membership witnesses require no assumption on the construction of the triangles.

The map is affine on the left. A mixture on the right changes weights $\lambda_i$ to $\lambda_i(1+t_i)/(1+t)$. The coefficients of both sets of upward displacements are nonnegative. Thus induction proves $x\ge0$ and the reduction proves the lower bound.

For the upper bound use $R$ to denote adding a root above its arguments and $R_k$ to denote adding one above $k$ equal copies. From $l=R()$ start at $R(R(l,R(R(l,l))))$ and apply $R_k$ in order
\[
3,8,5,7,7,7,8,8,12,8,14,8,17,8,19,8,20,8,22,9,36,9,37,9,41,9,41,9.
\]
The file \texttt{upper.py} computes the mean by mixing the two root-conditional means with weights $1/(1+t),t/(1+t)$, rounding products and divisions outwards at scale $10^{75}$. The two possible independence numbers sum the child maxima when absent and one plus the child absent values when present. This gives $\alpha=1374146486576168250571762717612$ and the claimed strict inequality.
\end{proof}
\section{A discrete equality set}
Let $P$ be an $A$ root above the $B$ star $S$ with two $A$ leaves. Put $b=\log(9/5)$, $a=13/9-3c$, $e=4/9$. These are $-\log t,x,d$ for $P$.
\begin{thm}
For an $A$-rooted forest put $u=-\log t$ and let $N$ count components other than $P$ up to rooted isomorphism, with multiplicity. For $.122\le p\le .14$,
\[
 x-pd\ge(a-pe)u/b+.003\,\operatorname{dist}(u/b,\mathbb Z)+3\cdot10^{-9}N.
\]
At $u=kb$ for any nonnegative integer $k$, the unique minimizing forest consists of $k$ copies of $P$.
\end{thm}
\begin{proof}
We give the exact tests implemented in \texttt{Forest\_phase.py}. First isolate $S$. For $H_0=(.49,.22,.88)$ write $s=H_0\cdot S$, identifying a forest with its triple. For $H_0=(i,j,k)$ set $H_1=(j+k-s,k,j+k)$. Now writing $H_1=(i,j,k)$ set $H_2=((i-ck)/2,j+k/2,k/2)$. Test the difference of each functional at an image from its value at the reference below. Here $l$ is an $A$ leaf and nonempty means a generator different from the empty triple.
\[
\begin{array}{ccl}
 &\text{reference}&\text{marked generator pairs}\\
 H_0&S&\text{nonempty left}\\
 H_1&l\sqcup l&\text{nonempty right or left }T<1/2\\
 H_2&l&\text{either nonempty}
\end{array}
\]
The minimum certified differences are $10^{-4}$ on marked pairs and $-10^{-9}$ otherwise. Empty output is tested separately with gap above $10^{-6}$. Each actual nonempty forest has $x\ge .023$ by checking $B$ on generators and adding. Since generator $x\le1$, weight on nonempty generators plus upward $x$ displacement is at least $.023$.

For the first test a nonempty left input therefore yields gap above $10^{-6}$, as its $x$ displacement has coefficient $.22$. With empty left input the difference is exactly the second difference on the child forest divided by $1+t$. In the second test a nonempty right input suffices. If $T<1/4$, at least half the left weight has generator coordinate below $1/2$. Otherwise right weights retain at least half their mass and right $x$ displacement has coefficient at least $(H_1)_3/8$. With empty right input the second difference equals the third on the remaining forest. For the third test a nonempty left input suffices, and with empty left input right $x$ displacement has coefficient at least $(H_2)_3/2$. All these displacement coefficients exceed $.001$, and $.023\cdot10^{-4}/2-10^{-9}>10^{-6}$. Hence $H_0\cdot V-s\ge5\cdot10^{-7}$ for every actual $B$ forest $V\ne S$.

For one new $A$ root above $V=(t,x,y)$ put $E=(1-p)(y+t)/(1+t)+px-c$. For $j=\pm1$ put $L=pe-a-.003j>0$. The desired single-component inequality with $|\log(1+t)/b-1|$ follows by bounding
\[
 b(1+t)E+L(1+t)\log(1+t)+.003jb(1+t).
\]
Replace $(1+t)\log(1+t)$ by its tangent at $.8$ plus $(t-.8)^2/4$, a lower bound by the second derivative. Replace $b$ throughout by $\beta=.587786664902$, subtract $.01(H_0\cdot V-s)$ and add $10^{-9}$ to form $G$. The series for $2\operatorname{arctanh}(2/7)$ gives $0<b-\beta<10^{-12}$. On the bounded hull $|y|\le2$, $0\le x,t\le1$, so substitution costs below $10^{-11}$.

For both endpoints of $p$ and both signs the checker verifies for every generator pair $v,w$ that
\[
 G(v)+G(w)\ge G_2(v-w),\qquad G_2(t,x,y)=\beta ptx+Lt^2/4.
\]
Averaging over two independent draws with the chosen convex weights gives $2G$ at their mean after subtraction. Both the exact and rounded polynomials increase along the rays. Affinity covers intermediate $p$. For $V\ne S$ the resulting surplus after division by $b(1+t)$ exceeds $3\cdot10^{-9}$. For $S$ use direct equality. Summation and the triangle inequality modulo one finish the proof.
\end{proof}
\section{Application to a branching pattern}
Give an $A$ root six children, each three children, each of these two children. Attach arbitrary $A$ forests below the 36 bottom $B$ vertices with each absence probability in $[.2294,.2306]$. A vertex with child product $T$ has marginal occupancy $(1-p_{\rm parent})T/(1+T)$. Each attached forest contributes $x-pd$ at its parent's occupancy $p$. Propagating the product intervals upwards and the occupancies downwards gives $.12247<p<.12310$ at the bottom. There $9/4<u/b<3$. The affine-in-each-variable part $p+(a-pe)u/b$ decreases in both variables. Taking their upper endpoints and the minimum distance to an integer, then adding the upper three levels' lower costs, gives total cost above $.009$ as verified by the same script. This excludes zero cost on this box. The unrestricted sharp constant remains undetermined.
\section*{AI assistance and verification status}
The human contributor directed problem selection, research objectives, and methodological choices. ChatGPT was extensively used for mathematical exploration, proof development, computational checks, literature exploration, and manuscript drafting. The two-colour reduction, polyhedral closure certificate, integer correction inequality, and numerical bounds have not been independently verified by a human expert. No claim of complete human understanding, independent human verification, or established priority is made.

\end{document}